\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{upquote}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Alternating projectors and Kloosterman moments on the Hulek--Verrill fourfold},pdfauthor={Christopher D. Long}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\Fr}{\operatorname{Frob}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\author{Christopher D. Long}
\date{29 December 2026}
\title{Alternating projectors and Kloosterman moments\\on the Hulek--Verrill fourfold}
\begin{document}
\maketitle
\begin{abstract}
At the all-ones parameter of the Hulek--Verrill fourfold, Jockers, Kotlewski and Kuusela found numerical evidence for an attractive K3 point. We prove the splitting on a smooth projective model. The diagonal period system is the five-dimensional sign summand for $S_6$. The extra $S_7$ symmetry splits it into summands of ranks three and two. After Tate twist and semisimplification these realize the seventh and fifth symmetric Kloosterman moments, respectively. The rank-two summand has types $(3,1)$ and $(1,3)$ and modular form \texttt{15.3.d.b}. The real part of a top form defined over $\mathbb R$ spans a rational direction. Two primes exclude any potential invariant line over $\Q_2$ in the rank-three summand. A finite-orbit hypothesis for Hodge classes then gives exactly one independent rational extreme charge.
\end{abstract}



\section{The diagonal family}
Jockers, Kotlewski and Kuusela \cite[(3.5), Sections 3.4--3.7]{J} identified an attractive K3 point at $\varphi=1$ by high-precision periods and local factors. They also reported a rational direction for the real part of the top period and evidence against a second one \cite[(3.63)--(3.69)]{J}. We prove the splitting and the rationality of the real direction on the smooth cover. The distinction between complex and rational subspaces matters here. An order-five period equation alone does not identify a rational subspace of the geometric cohomology. We do not assume their numerical period identities, mirror marking, or an identification of cycles on a resolution of the cyclic quotient.

Use the open torus of $\PP^6$ with coordinates $[x_1:\cdots:x_7]$, and put
\[
 \sum_{i=1}^7 x_i=0,\qquad \sum_{i=1}^6 x_i^{-1}+t x_7^{-1}=0.
\]
On $x_7=1$ this is the diagonal family of \cite[(3.5)]{J} with $t=1/\varphi$. Write $X_t$ for the smooth compactification of Section~\ref{model} and $X=X_1$. In Betti cohomology we use the complex fibre. All permutations of the first six coordinates act on the family. At $t=1$ we can also permute the seventh coordinate with any of them. Let $e_d$ denote the alternating idempotent of the permutations of the first $d$ coordinates, acting on cohomology. Since $e_6e_7=e_7e_6=e_7$, put
\[
 W=e_6 H^4(X,\Q),\qquad U=e_7 H^4(X,\Q),\qquad A=(e_6-e_7)H^4(X,\Q).
\]
Use the same projectors for the $\ell$-adic realizations, denoted by subscripts $\ell$. Let $M_{d,\ell}$ denote Yun's weight-zero representation in \cite[Theorem 1.1.6(i)]{Y} for odd $d$. We use geometric Frobenius.

\begin{theorem}\label{split}
The smallest complex flat subsystem containing the moving top line of the diagonal family has fibre $W_\C$ at one. The top period differential at this point is nonzero. The Hodge numbers of the rational decomposition $W=U\oplus A$ are
\[
\begin{array}{c|ccccc}
 & (4,0)&(3,1)&(2,2)&(1,3)&(0,4)\\\hline
 U&1&0&1&0&1\\
 A&0&1&0&1&0 .
\end{array}
\]
For every prime $\ell$, after semisimplification,
\[
 U_\ell(2)^{\rm ss}\simeq M_{7,\ell}^{\rm ss},\qquad
 A_\ell(2)^{\rm ss}\simeq M_{5,\ell}^{\rm ss}.
\]
For $p>7$, $p\ne\ell$, the trace on $A_\ell$ is $p\,a_p(g)$ for the newform $g$ of label \texttt{15.3.d.b}. For any nonzero algebraic top form defined over $\mathbb R$ on $X$, the real part of its Betti image spans a rational line.
\end{theorem}

Call a rational class in $B=H^{4,0}(X)\oplus H^{0,4}(X)$ an \emph{extreme charge}. Here the word charge only specifies the Hodge types. An \emph{attractive K3 point} in this period system means that $W^{3,1}\oplus W^{1,3}$ is defined over $\Q$, as in \cite[Section 3.4]{J}. This holds by Theorem~\ref{split}.

\begin{theorem}\label{one}
No line over $\Q_2$ in $U_2(2)$ is stable over any finite extension of $\Q$. In particular $e_7$ annihilates the classes of algebraic cycles of codimension two.
\end{theorem}

\begin{corollary}\label{cond}
Assume that rational Hodge classes in $U(2)$ have finite Galois orbit in their $2$-adic realization. Then the space of extreme charges has dimension one. If also the linear period test of \cite[Proposition 5.2]{L} holds, the projective top period is generic over $\overline{\Q}$ on the isotropic conic in $\PP(U_\C)$.
\end{corollary}

The two theorems are independent of the comparison assumptions in Corollary~\ref{cond}. Our trace computation is related to the torus equations and virtual schemes of Fu and Wan \cite{FW}. Yun \cite{Y} constructs the Galois representations that we use. Fres\'an, Sabbah and Yu \cite{FSY} construct motives for symmetric moments and compute their Hodge numbers. We identify two specific projectors on a single smooth fourfold and determine which part of its cohomology is swept out by the top line. We derive both signed counts from scratch, including the effect of fixing one coordinate and the contributions at the boundary.

\section{A smooth family and its boundary}\label{model}
Use the permutohedral toric variety $P$ for the braid fan in $\Z^7/\Z(1,\ldots,1)$. This is smooth and projective: the adjacent ratios in each ordering are a unimodular chart, and the fan is normal to the permutohedron. The two maps to $\PP^6$ by $x$ and $x^{-1}$ are morphisms. Intersect the corresponding hyperplane pullbacks. In an ordering $i_1,\ldots,i_7$ with $u_j=x_{i_{j+1}}/x_{i_j}$, the two local equations are
\[
 1+u_1+u_1u_2+\cdots+u_1\cdots u_6=0,\qquad
 c_{i_7}+c_{i_6}u_6+\cdots+c_{i_1}u_6\cdots u_1=0,
\]
where $c_7=t$ and all other $c_i=1$. A boundary orbit corresponds to an ordered partition into at least two blocks, with breaks at zero ratios. On each block the orbit has one projective torus. The first equation cuts a hyperplane in the first block, the other an inverse hyperplane in the last. Nonempty intersections require both end sizes at least two and are transverse on the orbit for $t\ne0$. This also proves that the intersection is the closure of its torus part.

In the torus, gradient dependence forces $x_i^2$ proportional to $c_i$. Thus over characteristic zero we work over $\mathbb G_m\setminus\{4,16,36\}$, since the square of a sum of six signs is $0,4,16$ or $36$. At one, the same argument gives smooth reduction for $p>7$, since a sum of seven signs is then nonzero. In particular the chart equations over $\Z[1/210]$ at one have independent relative differentials everywhere on the intersection. The product of the two hyperplane bundles is $-K_P$: the torus section $x_i x_i^{-1}$ of their product vanishes once on each boundary divisor, as seen from the product $u_1\cdots u_6$ in the chart. Adjunction gives trivial canonical bundle. Both individual negative bundles are acyclic, by pullback of $\mathcal O(-1)$ along the two toric birational maps to projective space (higher direct images of the structure sheaf vanish, equivalently use the successive coordinate blowups). The Koszul resolution with left term $K_P$ gives $H^0(\mathcal O_{X_t})=\C$ and $H^j(\mathcal O_{X_t})=0$ for $0<j<4$ over $\C$. The torus volume is the exterior product of the six logarithmic differentials of $x_i/x_7$ for $i\le6$. Dividing by the product of the two equations, a degree-zero function, cancels its boundary poles by the chart computation. The iterated residue is a generator of the canonical bundle. It transforms by the sign since the character lattice of the projective torus is the sum-zero lattice and the two equations are preserved by the permutations in question. In particular $H^{4,0}(X)\subset U_\C$.

\section{Signed counts}
For an $S_d$-variety over $\F_p$ apply the weighted count
\[
 N_d=\frac1{d!}\sum_{\sigma\in S_d}\sgn(\sigma)
 \#\operatorname{Fix}(\sigma\circ\mathrm{Frob})
\]
on geometric points, using the $p$-power map. On a proper smooth variety this equals the alternating geometric Frobenius trace on the alternating summand by the trace formula, or by applying the ordinary formula to each finite-order twist. Inversion of the permutation convention leaves the average unchanged.

Fix $\psi(x)=\exp(2\pi i x/p)$. For $d$ nonzero ordered coordinates in affine space, weight each fixed tuple further by
$\psi(a\sum x_i+b\sum x_i^{-1})$, where both sums are Frobenius fixed. Denote the resulting average by $C_d(a,b)$, starting at $C_0=1$. Then
\[
 \sum_{d\ge0}C_d(a,b)z^d=
 \begin{cases}
 (1+pz)/(1+z)&a=b=0,\\
 1/(1+z)&\text{exactly one is zero},\\
 1/(1-K(ab)z+pz^2)&ab\ne0,
 \end{cases}
 \quad K(c)=\sum_{x\in\F_p^\times}\psi(x+c/x).
\]
Indeed a tuple with repetitions contributes zero by cancellation in its stabilizer. Distinct tuples give one term per Frobenius-stable set of roots, with the sign of the Frobenius permutation. A Frobenius orbit of size $j$ and additive-character weight $w$ contributes the factor $1+(-1)^{j-1}wz^j$. Thus the series is $1/L(-z)$, where $L(z)$ sums the same weights over all monic polynomials with nonzero constant term, including repetitions. For a monic polynomial of degree $d\ge2$ with coefficients $b_i$ in increasing order, the sums of roots and reciprocals are $-b_{d-1}$ and $-b_1/b_0$. For $d\ge3$ at least one free coefficient cancels when $(a,b)\ne(0,0)$. For $d=2$ the sum over $b_1$ contributes $p$ precisely at $b_0=-b/a$ if $ab\ne0$, and zero for exactly one nonzero character. The linear term is $K(ab)$ or $-1$ respectively. The trivial case counts $(p-1)p^{d-1}$ polynomials of positive degree. This proves the formula.

At $t=1$ the boundary contributes zero to both averages. Group the ordered partitions by their permutation orbits. In the sum for one orbit only permutations preserving the ordered blocks contribute, and orbit--stabilizer reduces the average to one representative with its stabilizer. At least one end block of size $j\ge2$ avoids the distinguished index $7$, even for $S_6$. Its full symmetric group acts independently. After inversion if necessary, the corresponding projective hyperplane in a torus has sign count
\[
 \frac1{p(p-1)}\sum_a C_j(a,0)=0.
\]
For the projective division, every fixed projective point has exactly $p-1$ fixed affine lifts: rescale an arbitrary lift to kill its Frobenius multiplier. The same division will apply to all seven coordinates.

Write $h_j(c)$ for the complete symmetric polynomial of degree $j$ in roots of $z^2+K(c)z+p$, and $m_j=\sum_{c\ne0}h_j(c)$, with the convention of \cite[Definitions 1.1.1--1.1.3]{Y}. Then $C_j(a,b)=(-1)^jh_j(ab)$ for $ab\ne0$. Fourier inversion on the two equations gives
\[
 N_7=\frac{\sum_{a,b}C_7(a,b)}{p^2(p-1)}
     =\frac{-1-m_7}{p^2}.
\]
For $S_6$ set $x_7=-1$, so both sums must equal one. For $c\ne0$ the sum of $\psi(-a-b)$ over $ab=c$ is $K(c)$. Thus
\begin{align*}
 p^2N_6&=\sum_{a,b}\psi(-a-b)C_6(a,b)\\
 &=1-p-2+\sum_{c\ne0}K(c)h_6(c)
 =-1-p-m_7-pm_5,
\end{align*}
since $K h_6=-h_7-p h_5$. In particular $N_6-N_7=(-1-m_5)/p$. The extra factor $p$ relative to the corresponding surface trace is essential.

\section{From traces to rational summands}
Yun \cite[Theorem 1.1.6(i)]{Y} gives $-1-m_d=p^{(d+1)/2}\Tr(\Fr_p|M_{d,\ell})$ for $p>d$, $p\ne\ell$. These orthogonal representations are pure of weight zero by their smooth projective subquotient realization and have dimensions $(d-1)/2$. Thus the alternating traces of the $e_7$ and $e_6-e_7$ summands are the traces of $M_{7,\ell}(-2)$ and $M_{5,\ell}(-2)$ respectively.

Indeed for $e_7$ the trace is $p^{-2}p^4\Tr(\Fr_p|M_{7,\ell})$, and for $e_6-e_7$ it is $p^{-1}p^3\Tr(\Fr_p|M_{5,\ell})$. These are identities at every $p>7$ distinct from $\ell$. Move the odd cohomology to the other side. Chebotarev density gives equality of the continuous characters, and Brauer--Nesbitt gives equality after semisimplification. Each summand in degree $i$ has pure weight $i$ by smoothness and projectivity \cite{W}. No simple constituent can occur in different weights, by comparing any good Frobenius. Consequently only degree four survives, with the stated semisimplifications. Betti comparison gives dimensions three and two. This argument does not require semisimplicity of the full cohomology.

For $d=5$, the classical modular formula of Livn\'e and Peters--Top--van der Vlugt \cite{Li,PTV}, in the normalization recorded in \cite[Section 1.1, item (i) before Conjecture 1.1.4]{Y}, identifies $(-1-m_5)/p^2$ with the weight-three level-15 coefficient with character $(\cdot/15)$. The two normalized forms in this space are distinguished by $a_2=\pm1$ \cite{DB}. At $2$ the polynomial is $z^2+z+2$, giving $h_5=-5$ and $a_2=1$. Alternatively $m_5(17)=4045$ gives $a_{17}=-14$. The label is \texttt{15.3.d.b}. Its determinant at good primes is $(p/15)p^2$ in the weight-two realization, consistent with Yun's determinant after twisting. The seventh factor has the Evans trace formula of \cite[Conjecture 1.1.4(i), Theorem 1.1.5]{Y}.

\section{Which period system?}
Along the diagonal the sign part for $S_6$ is a rational variation of rank five containing the top line. We prove it is generated by the top periods. This avoids identifying a formal solution basis with a rational basis of geometric cycles.

Set $x_7=-1$, let $x_i>0$ for $i\le6$, impose $\sum_{i=1}^6 x_i=1$ and put
\[
 f=\sum_{i=1}^6 1/x_i,\quad
 \omega=\frac{dx_1\cdots dx_5}{x_1\cdots x_6},\quad
 V(T)=\int_{f\le T}\omega .
\]
For real $T>36$ the level $f=T$ is a compact regular four-cycle by strict convexity and divergence at the boundary. Its orientation is chosen by $df$. Differentiating by the level variable shows $V'(T)=\int_{f=T}\omega/df$, using the Gelfand--Leray form. This is a period of the top residue up to sign, by first taking the residue of the sum equation in the logarithmic volume. The cycle varies locally by isotopy.

For large $T$,
\[
 c(\log T)^5\le V(T)\le C(\log T)^5
\]
for positive constants. For the upper bound split according to a largest coordinate, which is at least $1/6$, eliminate it, and use $x_i\ge 1/T$ on the remaining five. For the lower bound take $12/T\le x_i\le1/12$ independently for $i\le5$. Then $x_6\ge7/12$ and $f\le 5T/12+12/7$.

Consider the space of scalar periods obtained by pairing the algebraic residue with all complex flat cycles on a sector at infinity. This space is stable under analytic continuation about infinity. By regular singularity and quasi-unipotence \cite[Sections V--VII]{K}, after a finite power covering $s=T^{-1/e}$ the monodromy $M$ is unipotent. In a basis of period functions multiply the column by $\exp(-(\log s)\log M/(2\pi i))$. The result is single-valued with moderate growth and hence meromorphic at zero. Undoing the exponential gives a convergent Laurent expansion with a finite principal part and polynomial logarithms. If the dimension of the space of top-period functions on a simply connected sector were at most four, the logarithms would have degree at most three: each turn acts by translation of the logarithm after the cover, so a highest power $j$ generates at least $j+1$ independent branches by finite differences. Integrating back in $T$, a nonzero leading power $T^\alpha$ of $V'$ with $\alpha>-1$ would violate the upper bound. Powers $\alpha\le-1$ give at most $O((\log T)^4)$ for $V$, contradicting the lower bound. More explicitly, at the first nonzero Laurent coefficient collect all logarithms into one polynomial. Integration raises its degree by one at exponent $-1$ and otherwise preserves the leading degree with exponent increased by one, up to an integration constant. The remaining terms are smaller by a positive fractional power before integration. This proves the five-dimensional assertion since the dimension of the period functions is the dimension of the span of the top lines in a flat marking, by duality.

No Hodge step between $4$ and $0$ in this sign system can be missing. If $W^{p,4-p}=0$ with $1\le p\le3$, then $F^{p+1}W=F^pW$ and transversality makes $F^{p+1}W$ a proper flat subsystem containing the top line. Thus each type has dimension one. At one the rank-three rational summand $U$ contains both extremes and its remaining type must be $(2,2)$ by symmetry. This proves the AK3 splitting. Let $c$ be the rational involution on $U$ induced by geometric complex conjugation. The comparison with \'etale cohomology identifies it with complex conjugation in the Galois action. The Tate twist by two has sign $+1$. Since determinants are unchanged by semisimplification, Yun's determinant formula gives
\[
 \det(c|U)=\left(\frac{-1}{105}\right)=+1.
\]
On the extreme plane $c$ exchanges the two lines and has determinant $-1$. Therefore the middle line has sign $-1$, and the rational $+1$ eigenspace lies in the extreme plane and has dimension one. For the Betti image $v$ of a real-defined top form, $cv=\bar v$ by integration. Hence $\operatorname{Re}v$ spans the asserted direction, since the extreme lines are distinct.

\paragraph{The derivative at one.}
We check that the first variation really sees $A^{3,1}$. For the toric boundary $D$ on $P$, the logarithmic tangent bundle is trivial. The cokernel of its inclusion in $T_P$ is the sum of the normal bundles of the boundary divisors, viewed as sheaves supported there. Restriction to $X$ keeps this sequence exact by transversality. Each nonempty divisor section on $X$ has no sections of the ambient normal bundle, as follows.

For a break into blocks $I,J$ the boundary divisor is the product of the two permutohedral varieties on $I,J$ (the remaining ordered refinements are independent). Its normal bundle is the inverse of the product of the inverse-coordinate hyperplane bundle on $I$ and the direct-coordinate hyperplane bundle on $J$. Indeed the local conormal generator at the break is $x_j/x_i$ with $i$ last in $I$, $j$ first in $J$. Ratios of such generators on overlaps are exactly the transitions of the frames $x_i^{-1}x_j$. Its section by $X$ is a product of the closures of the direct and inverse torus hyperplanes on $I$ and $J$ respectively, by the chart equations and transversality. Each factor is irreducible, and at least one has positive dimension. The dual normal bundle is globally generated and its morphism is nonconstant there since inversion on a torus is an isomorphism. Its inverse has no section: a nonzero section multiplied by the generating sections would give constants forcing a constant map.

It follows that all global sections of $T_P|_X$ are torus fields. If the deformation in $t$ were trivial to first order, its normal section would lift to such a field by the normal sequence. On the torus its first component would require $\sum_i a_i x_i=0$ on $X$ for the infinitesimal scalings $a_i$. But the projective torus part spans the sum-zero hyperplane: its span is nonzero and $S_7$-stable in the irreducible standard representation. Thus all $a_i$ coincide. The resulting field is zero, whereas the second equation varies by $1/x_7$. Thus the Kodaira--Spencer class is nonzero. Contraction with the top form identifies $H^1(T_X)$ with $H^{3,1}(X)$ and computes the derivative modulo the top line. Its image belongs to $W^{3,1}=A^{3,1}$. This finishes Theorem~\ref{split}.

\section{A second charge and two primes}
\begin{proof}[Proof of Theorem~\ref{one}]
The cup product restricts perfectly to $U_2(2)$ since $e_7$ is self-adjoint. Suppose a line over $\Q_2$ were stable over a finite extension. Some positive power of each Frobenius element below would preserve that same line.

On the orthogonal space $U_2(2)$ the determinant at $p$ is $(p/105)$ by Yun. At both primes in the table this is $+1$. The eigenvalues are $1,\lambda,\lambda^{-1}$ with $\lambda+\lambda^{-1}=b/p^2$, where $b=(-1-m_7)/p^2-p^2$. For reproducibility, compute in $\Z[z]/(z^p-1)$ with $K(c)=\sum_{x\ne0} z^{x+c/x}$. Start with $h_0=1$, $h_1=-K(c)$ and take $h_{j+1}=-K(c)h_j-p h_{j-1}$. Sum $h_7$ over $c\ne0$. All nonconstant coefficients coincide by scaling $x\mapsto ux$, $c\mapsto u^2c$. Subtract the coefficient of $z$ from the constant coefficient to evaluate at a primitive root. The results are
\[
\begin{array}{r|r|r|r|r}
 p&m_7& b& b^2-4p^4&\text{square class in }\Q_2\\\hline
13&23828&-310&-18144&2\\
23&254448&-1010&-99264&1
\end{array}
\]
Neither ratio $b/p^2$ is integral, so $\lambda$ cannot be a root of unity. At 13 the discriminant is nonsquare over $\Q_2$. The two reciprocal eigenvalues are exchanged by quadratic conjugation. Their positive powers remain distinct and conjugate, so no power has either of these powered eigenvalues in $\Q_2$. The hypothetical line must therefore be the $1$-eigenspace at 13. It is nonisotropic since it is orthogonal to the two other eigenlines and the full form is nondegenerate. At both primes we can now take powers acting trivially on it, squaring if necessary. On the same binary orthogonal complement both powers are rotations with distinct reciprocal eigenvalues. Their discriminants must have the same square class: in a diagonal form $\langle a,c\rangle$ a determinant-one isometry has matrix
$\left(\begin{smallmatrix}u&-cv\\av&u\end{smallmatrix}\right)$ with $u^2+acv^2=1$, hence discriminant $-4acv^2$. Yet powering multiplies the original discriminant by the nonzero rational square
\[
 \left(\frac{\lambda^j-\lambda^{-j}}{\lambda-\lambda^{-1}}\right)^2,
\]
by the two-term recurrence. Removing the powers $2^5$ and $2^6$ from the two discriminants leaves odd parts $-567$ and $-1551$, both $1$ modulo $8$. The square classes are different, a contradiction.

A cycle defined over a number field has class fixed over that field after twisting. For a complex cycle spread its components in flat families over connected smooth bases over $\overline{\Q}$ and specialize to algebraic points. Equivalently use smooth opens of the reduced closures of their Hilbert points. The Betti class on the constant variety is locally constant in each such family and thus agrees with that of the specialization. Since the projector is defined over $\Q$, a nonzero projected class would supply the excluded line.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cond}]
If there are two independent rational charges, $B$ is rational, and its cup orthogonal in $U$ is the rational middle line by Hodge types and nondegeneracy. After twisting this gives a nonzero Hodge class contrary to Theorem~\ref{one} and the finite-orbit assumption. Theorem~\ref{split} supplies the lower bound.

The top period $[v]$ lies on the nonsingular cup conic in $\PP(U_\C)$. If it were algebraic, its finite set of coefficient conjugates would be cut out by rational homogeneous equations. Take $v$ from a top form over $\overline{\Q}$. For an equation of degree $d$, extend it by $e_7$ to $H^4$ and polarize. This gives a rational row on $H^4(X)^{\otimes d}(2d)$ vanishing on $v^{\otimes d}$ times the nonzero comparison factor of the twist. The linear test of \cite[Proposition 5.2]{L} makes it vanish on the whole orbit under the complex Mumford--Tate group of $H^4$ with the Tate line adjoined, since that group preserves every rational Hodge substructure in the construction. The group is connected, so it fixes $[v]$ and by conjugation also $[\bar v]$. The orbit span of the rational extreme charge is rational by the group coaction over $\Q$, lies in $B$, and contains both extreme lines by the two Hodge characters. This contradicts rank one. A nonalgebraic point of an irreducible curve over $\overline{\Q}$ is generic.
\end{proof}

The finite-orbit assumption follows, for example, from the rational Hodge conjecture in codimension two for $X$ by the specialization argument above. It also follows if one accepts the simultaneous $2$-adic assertion of Goel \cite[Theorem 1.1(2)]{G}. Indeed every automorphism of $\overline{\Q}$ extends to $\C$, and $X$ is defined over $\Q$. The orbit then lies in the countable set of rational Hodge classes under comparison. A countable compact homogeneous orbit must be finite by the Baire theorem. We have kept both recent comparison inputs explicit and separate from the geometric and modular assertions.

\paragraph{Scope.}
This calculation identifies a rational direction without fixing an integral marking. It leaves open the exact integral coordinates proposed in \cite{J}, a specific geometric correspondence with a K3 fibre and the critical-value identities.

\paragraph{Provenance.}
Christopher D. Long directed the research. OpenAI Codex developed the arguments, wrote the verification code, checked the references and generated most of the text. No part has been checked and understood by a human.

\end{document}